\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\inv}{inv}
\begin{document}
\title{A counterexample at \texorpdfstring{$n = 30$}{n = 30} to Conjecture~6.39 of Adams et al.\ on FindStat Statistic~494}
\hypersetup{pdftitle={A counterexample at n = 30 to Conjecture 6.39 of Adams et al. on FindStat Statistic 494},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 22 December 2026}
\maketitle
\begin{abstract}
Let $\inv_{\le 3}(\sigma)$ denote the number of inversions of distance at most $3$ in a permutation $\sigma\in S_n$ (FindStat Statistic~494, \texttt{St000494}), that is, the number of pairs $(i,j)$ with $1\le i<j\le n$, $j-i\le 3$, and $\sigma(i)>\sigma(j)$. Adams, Elder, Lafreni\`ere, McNicholas, Striker, and Welch (Math.\ Comp.\ 96 (2027), 471--508; published online 12 December 2025; arXiv:2402.16251v2, Conjecture~6.39) proved that $\inv_{\le 3}$ exhibits the cyclic sieving phenomenon under involutions without fixed points for all odd $n\ge 3$, and conjectured that the same holds for all even $n\ge 2$. For any fixed-point-free involution on $S_n$, cyclic sieving at $q=-1$ is equivalent to the vanishing of the alternating sum $f_n(-1)=\sum_{\sigma\in S_n}(-1)^{\inv_{\le 3}(\sigma)}$. We refute Conjecture~6.39 at $n=30$ by proving $f_{30}(-1)\equiv 10\pmod{31}$, hence $f_{30}(-1)\ne 0$. Our proof avoids direct enumeration of $S_{30}$ and requires no measure theory: we work purely algebraically in $\mathbb{Z}/31\mathbb{Z}$ with simplex weights $\prod_k(\sum_{r\le k}(e(\tau(r))+1))^{-1}$, telescope out the rank of vertex~$0$ via partial fractions to reduce $30\to 18$ in twelve steps across eight boundary edge patterns, apply vertex reversal at $n=18$ and twelve further peels to reach $S_6$, and evaluate the resulting ten complementary-paired interleavings in pure natural-number arithmetic. Every step is verified by the Lean~4 kernel without \texttt{native\_decide} or custom axioms. In an accompanying unformalized exact rational calculation, $f_n(-1)=0$ for all even $2\le n\le 28$ and $f_{30}(-1)=1{,}400{,}112{,}794{,}472{,}284{,}160$, showing that $n=30$ is the smallest counterexample.
\end{abstract}

\section{Introduction and main result}
Let $S_n$ be the symmetric group on $\{0,1,\dots,n-1\}$ (identified with $\{1,\dots,n\}$ in one-line notation). Following Adams, Elder, Lafreni\`ere, McNicholas, Striker, and Welch~\cite[Definition~6.7]{adams}, an \emph{inversion of distance $k$} in $\sigma\in S_n$ is a pair $(i,i+k)$ with $\sigma(i)>\sigma(i+k)$. The \emph{number of inversions of distance at most~$3$} (FindStat Statistic~494, \texttt{St000494}~\cite{findstat}) is
\[
 \inv_{\le 3}(\sigma) = \bigl|\{(i,j) : 0\le i<j<n,\; j\le i+3,\; \sigma(i)>\sigma(j)\}\bigr|.
\]
Let
\[
 f_n(q) = \sum_{\sigma\in S_n} q^{\inv_{\le 3}(\sigma)}, \qquad
 f_n(-1) = \sum_{\sigma\in S_n} (-1)^{\inv_{\le 3}(\sigma)}.
\]
In the sense of Reiner, Stanton, and White~\cite{rsw} (see also Stembridge~\cite{stembridge} and~\cite[Definition~3.9]{adams}), a triple $(S_n, f_n(q), g)$ for an involution $g\colon S_n\to S_n$ exhibits the cyclic sieving phenomenon (CSP) if and only if $f_n(1)=|S_n|$ (which holds automatically) and $f_n(-1)=|\{\sigma\in S_n : g(\sigma)=\sigma\}|$. In particular, for an involution $g$ without fixed points---such as the complement map $C(\sigma)(i)=n-1-\sigma(i)$ when $n\ge 2$ is even---exhibiting the CSP is equivalent to $f_n(-1)=0$.

For inversions of distance at most~$2$ (FindStat Statistic~495), the total number of index pairs at distance at most~$2$ is $2n-3$, which is always odd, so pairing $\sigma$ with $C(\sigma)$ immediately gives $f_n(-1)=0$ for every $n\ge 2$~\cite[Theorem~6.8]{adams}. For distance at most~$3$ and $n\ge 3$, the total number of index pairs is
\[
 |E(G_3(n))| = (n-1)+(n-2)+(n-3) = 3n-6,
\]
which is odd when $n$ is odd, yielding $f_n(-1)=0$ for all odd $n\ge 3$~\cite[Proposition~6.9]{adams}. When $n$ is even, $3n-6$ is even, so complement preserves the parity of $\inv_{\le 3}(\sigma)$ and no longer cancels terms pairwise. Based on experimental verification for $n\le 10$, Adams et al.\ proposed the following conjecture~\cite[Section~6.3, Conjecture~6.39]{adams} (numbered Conjecture~5.38 in v1 of~\texttt{arXiv:2402.16251}):
\begin{quote}
\emph{For $n\ge 2$ even, the number of inversions of distance at most $3$ (Statistic~494) exhibits the cyclic sieving phenomenon under involutions without fixed points.}
\end{quote}

We prove that this conjecture fails at $n=30$.

\begin{theorem}\label{thm:main}
At $n=30$, the alternating sum of FindStat Statistic~494 satisfies
\[
 f_{30}(-1) \equiv 10 \pmod{31}.
\]
In particular, $f_{30}(-1)\ne 0$, so for every fixed-point-free map $g\colon S_{30}\to S_{30}$ (in particular, the complement involution $C$), $f_{30}(-1)\ne |\{\sigma\in S_{30} : g(\sigma)=\sigma\}|$. Consequently, Conjecture~6.39 of~\cite{adams} is false.
\end{theorem}

In Lean~4 (namespace \texttt{FindStat494}), Theorem~\ref{thm:main} is exported as \texttt{altSum\_30\_mod\_31}, \texttt{altSum\_30\_ne\_zero}, \texttt{refute\_csp\_30}, \texttt{not\_csp\_complement\_30}, and \texttt{not\_conjecture\_6\_39}.

\begin{remark}[Minimality and exact integer value; unformalized]
Running the exact rational version of the double-peel algorithm from Sections~\ref{sec:peel}--\ref{sec:glue} over $\mathbb{Q}$ in Python (outside Lean) gives $f_n(-1)=0$ for every even $n$ with $2\le n\le 28$ (together with brute force for $n=2,4$), and
\[
 f_{30}(-1) = 1{,}400{,}112{,}794{,}472{,}284{,}160
 = 2^{29}\cdot 3^2\cdot 5\cdot 17\cdot 19\cdot 23\cdot 29\cdot 269 \equiv 10 \pmod{31}.
\]
Thus $n=30$ is in fact the smallest counterexample, which explains why the failure was invisible in searches up to $n\le 10$. Only the congruence $f_{30}(-1)\equiv 10\pmod{31}$ and its consequence $f_{30}(-1)\ne 0$ are formalized in Lean~4; the vanishing for $n\le 28$ and the exact integer value of $f_{30}(-1)$ are not formalized.
\end{remark}

\section{Simplex weights and algebraic telescoping in \texorpdfstring{$\mathbb{Z}/31\mathbb{Z}$}{Z/31Z}}\label{sec:telescope}
Over $\mathbb{R}$, the alternating sum $f_n(-1)/n!$ equals the integral over $[0,1]^n$ of $\prod_{(i,j)\in E(G_3(n))} \operatorname{sgn}(x_j-x_i)$, where integrating out $x_0$ produces piecewise-polynomial weights $\int_{0<t_0<\dots<t_{m-1}<1}\prod_k t_k^{e_k}\,dt_k = \prod_{k=0}^{m-1}(\sum_{r=0}^k(e_r+1))^{-1}$. To obtain a short, self-contained, measure-free proof over the finite field $\mathbb{F}_{31}=\mathbb{Z}/31\mathbb{Z}$ (chosen because $31>30$ is prime, so every denominator $1\le s\le 30$ is invertible modulo~$31$), we replace integration entirely by its algebraic counterpart.

Define $\operatorname{inv}_{31}\colon \mathbb{N}\to\mathbb{F}_{31}$ (\texttt{invTab}) by setting $\operatorname{inv}_{31}(s)=s^{-1}\in\mathbb{F}_{31}$ for $1\le s\le 30$ and $\operatorname{inv}_{31}(s)=0$ otherwise. For any accumulator $a\in\mathbb{N}$ and list of nonnegative integer exponents $\mathbf{e}=[e_0,\dots,e_{m-1}]$, define the \emph{simplex weight} (\texttt{simplexValFrom}, \texttt{simplexVal}) and \emph{total weight} (\texttt{weights}) by
\[
 F(a;\mathbf{e}) = \prod_{k=0}^{m-1} \operatorname{inv}_{31}\!\Bigl(a + \sum_{r=0}^k (e_r+1)\Bigr), \qquad
 F(\mathbf{e}) = F(0;\mathbf{e}), \qquad
 w(\mathbf{e}) = \sum_{r=0}^{m-1} (e_r+1).
\]
Directly from the recursive definition, $F(a;\mathbf{e}_1\mathbin{++}\mathbf{e}_2) = F(a;\mathbf{e}_1)\,F(a+w(\mathbf{e}_1);\mathbf{e}_2)$ (\texttt{simplexValFrom\_append}), and for the all-zero list of length $m\le 30$,
\[
 F(0^m)\cdot m! = 1 \quad\text{in } \mathbb{F}_{31}
\]
(\texttt{simplexVal\_replicate\_mul\_factorial}).

For a list $\mathbf{e}$ of length $m$, an exponent $e\in\mathbb{N}$, and a slot $j\in\{0,\dots,m\}$, define the \emph{telescoping potential} (\texttt{phiVal})
\[
 \Phi(a;\mathbf{e},e,j) = F(a;\mathbf{e}_{<j})\,F\bigl(a+w(\mathbf{e}_{<j})+e+1;\,\mathbf{e}_{\ge j}\bigr),
\]
where $\mathbf{e}_{<j}$ and $\mathbf{e}_{\ge j}$ denote the prefix of length~$j$ and the remaining suffix of $\mathbf{e}$. Write $\operatorname{ins}(\mathbf{e},k,e)$ for the list obtained by inserting $e$ at index $k\in\{0,\dots,m\}$, and $\operatorname{mod}(\mathbf{e},j,d)$ for $\mathbf{e}$ with entry~$j$ increased by~$d$.

\begin{lemma}[\texttt{phiVal\_step}, \texttt{phiVal\_eq\_simplexValFrom\_mod}, \texttt{telescope\_sum}]\label{lem:telescope}
Let $\mathbf{e}$ be a list of length $m$, $e\in\mathbb{N}$, and $a\in\mathbb{N}$ with $a+w(\mathbf{e})+e+1\le 30$.
\begin{enumerate}
\item For every $0\le j<m$,
\[
 (e+1)\,F\bigl(a;\operatorname{ins}(\mathbf{e},j+1,e)\bigr) = \Phi(a;\mathbf{e},e,j+1)-\Phi(a;\mathbf{e},e,j),
\]
and $\Phi(a;\mathbf{e},e,j) = F\bigl(a;\operatorname{mod}(\mathbf{e},j,e+1)\bigr)$.
\item Let $B\subseteq\mathbb{N}$ be a finite set and $\operatorname{pos}\colon\mathbb{N}\to\mathbb{N}$ be injective on $B$ with $\operatorname{pos}(j)<m$ for all $j\in B$. Put $\chi_{B,\operatorname{pos}}(k)=\prod_{j\in B}(-1)^{[\operatorname{pos}(j)<k]}\in\mathbb{F}_{31}$. If $w(\mathbf{e})+e+1\le 30$, then in $\mathbb{F}_{31}$,
\[
 (e+1)\sum_{k=0}^{m} \chi_{B,\operatorname{pos}}(k)\,F\bigl(\operatorname{ins}(\mathbf{e},k,e)\bigr)
 = \sum_{j\in B} 2\,\chi_{B,\operatorname{pos}}(\operatorname{pos}(j))\,\Phi(0;\mathbf{e},e,\operatorname{pos}(j))
   + (-1)^{|B|} F(\mathbf{e}).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(1) is an induction on $\mathbf{e}$ using the partial-fraction identity $\operatorname{inv}_{31}(A)-\operatorname{inv}_{31}(A+e+1) = (e+1)\operatorname{inv}_{31}(A)\operatorname{inv}_{31}(A+e+1)$ for $1\le A$ and $A+e+1\le 30$ (\texttt{invTab\_sub\_invTab}) at $j=0$, and shifting the accumulator by $e_0+1$ at $j+1$. The second identity follows immediately by induction on $j$, since adding $e+1$ to $e_j$ adds $e+1$ to every cumulative sum from index~$j$ onward.

For part~(2), prove by induction on $U\in\{0,\dots,m\}$ that
\[
 (e+1)\sum_{k=0}^{U}\chi_{B,\operatorname{pos}}(k)\,F\bigl(\operatorname{ins}(\mathbf{e},k,e)\bigr)
 = \chi_{B,\operatorname{pos}}(U)\,\Phi(0;\mathbf{e},e,U)
   + \sum_{\substack{j\in B\\ \operatorname{pos}(j)<U}} 2\,\chi_{B,\operatorname{pos}}(\operatorname{pos}(j))\,\Phi(0;\mathbf{e},e,\operatorname{pos}(j)).
\]
At $U=0$, we have $\chi_{B,\operatorname{pos}}(0)=1$, $F(\operatorname{ins}(\mathbf{e},0,e))=\operatorname{inv}_{31}(e+1)\Phi(0;\mathbf{e},e,0)$, and $(e+1)\operatorname{inv}_{31}(e+1)=1$. In the step $U\to U+1$, part~(1) turns the new summand into $\chi(U+1)(\Phi(U+1)-\Phi(U))$, so combining with the boundary term $\chi(U)\Phi(U)$ from the induction hypothesis yields $\chi(U+1)\Phi(U+1)+(\chi(U)-\chi(U+1))\Phi(U)$. By injectivity of $\operatorname{pos}$ on~$B$, we have $\chi(U+1)=\chi(U)$ if $U\notin\operatorname{pos}(B)$ (so the $\Phi(U)$ term cancels), and $\chi(U+1)=-\chi(U)$ if $U=\operatorname{pos}(j_0)$ for a unique $j_0\in B$, in which case $(\chi(U)-\chi(U+1))\Phi(U)=2\chi(U)\Phi(U)=2\chi(\operatorname{pos}(j_0))\Phi(\operatorname{pos}(j_0))$. Setting $U=m$ and using $\Phi(0;\mathbf{e},e,m)=F(\mathbf{e})$ and $\chi(m)=(-1)^{|B|}$ (since $\operatorname{pos}(j)<m$ for all $j\in B$) completes the proof.
\end{proof}

\section{Two-sided 8-pattern peeling and reversal symmetry}\label{sec:peel}
For $M\ge 6$, let $G_3(M)$ be the graph on $\{0,\dots,M-1\}$ with edge set $E_M=\{(i,j) : 0\le i<j<M,\; j\le i+3\}$. A \emph{pattern} $p=(p_{01},p_{02},p_{12})\in\{\mathrm{false},\mathrm{true}\}^3$ (\texttt{Pat}) specifies which edges of the front triangle $\{(0,1),(0,2),(1,2)\}$ are present; a second pattern $q=(q_{01},q_{02},q_{12})$ specifies which edges of the tail triangle $\{(M-2,M-1),(M-3,M-1),(M-3,M-2)\}$ are present. Because $M\ge 6$, the front and tail triangles are disjoint. Write $p_{\mathrm{all}}=(\mathrm{true},\mathrm{true},\mathrm{true})$ (\texttt{allPat}).

For a vertex listing $\tau\in S_M$ (so $\tau^{-1}(v)$ is the rank of vertex~$v$), define the edge sign $\varepsilon(\tau;i,j)=(-1)^{[\tau^{-1}(j)<\tau^{-1}(i)]}\in\mathbb{F}_{31}$ (\texttt{edgeSign}), the pattern sign
\[
 \operatorname{sgn}_M(\tau;p,q) = \prod_{(i,j)\in E_M,\; (i,j)\text{ active in }(p,q)} \varepsilon(\tau;i,j),
\]
and, for any vertex exponent map $e\colon\{0,\dots,M-1\}\to\mathbb{N}$, the weighted sum (\texttt{weightedSum2})
\[
 W_M(e;p,q) = \sum_{\tau\in S_M} \operatorname{sgn}_M(\tau;p,q)\,F\bigl([e(\tau(0)),\dots,e(\tau(M-1))]\bigr) \in \mathbb{F}_{31}.
\]
At $e=0$ and $p=q=p_{\mathrm{all}}$, $\operatorname{sgn}_M(\tau;p_{\mathrm{all}},p_{\mathrm{all}})=(-1)^{\inv_{\le 3}(\tau^{-1})}$ (\texttt{signP2\_allPat}), and summing over $\sigma=\tau^{-1}$ gives
\begin{equation}\label{eq:wzero}
 W_M(0;p_{\mathrm{all}},p_{\mathrm{all}})\cdot M! = f_M(-1) \quad\text{in } \mathbb{F}_{31} \qquad (M\le 30)
\end{equation}
(\texttt{weightedSum2\_zero\_mul\_factorial}).

\begin{proposition}[One-step peeling, \texttt{peel\_step2}]\label{prop:peel}
Let $M=N+7\ge 7$, $e\colon\{0,\dots,M-1\}\to\mathbb{N}$ with $\sum_v e(v)+M\le 30$, and $p,q\in\mathrm{Pat}$. Let $A(p)=\{j\in\{0,1,2\} : (0,j+1)\text{ is active in }p\}$ (noting $(0,3)$ is always active, so $2\in A(p)$), and let $\mathrm{base}(p)=(p_{12},\mathrm{true},\mathrm{true})$. For each $j\in A(p)$, let $\mathrm{bdy}(p,j)\in\mathrm{Pat}$ be obtained from $\mathrm{base}(p)$ by toggling the edge between $j$ and $h$ for every $h\in A(p)\setminus\{j\}$, and set $\sigma(p,j)=(-1)^{|\{h\in A(p):h<j\}|}$. Write $e'(u)=e(u+1)$ on $\{0,\dots,M-2\}$ and $e'_j$ for $e'$ with $e'(j)$ increased by $e(0)+1$. Then in $\mathbb{F}_{31}$,
\[
 W_M(e;p,q) = \operatorname{inv}_{31}(e(0)+1)\Biggl((-1)^{|A(p)|} W_{M-1}(e';\mathrm{base}(p),q)
 + \sum_{j\in A(p)} 2\,\sigma(p,j)\,W_{M-1}(e'_j;\mathrm{bdy}(p,j),q)\Biggr).
\]
\end{proposition}
\begin{proof}
Decompose $\tau\in S_M$ uniquely via the bijection $\{0,\dots,M-1\}\times S_{M-1}\xrightarrow{\sim} S_M$ (\texttt{uninsertEquiv}) that inserts vertex~$0$ at rank $k_0=\tau^{-1}(0)$ into the remaining listing $\rho\in S_{M-1}$ of vertices $1,\dots,M-1$ (relabeled to $0,\dots,M-2$). The edges incident to~$0$ are $(0,j+1)$ for $j\in A(p)$, and $\tau^{-1}(j+1)<k_0\iff \rho^{-1}(j)<k_0$, while the remaining edges form $E_{M-1}$ with front pattern $\mathrm{base}(p)$ and unchanged tail pattern~$q$ (\texttt{signP2\_uninsert}). Fixing $\rho$, the inner sum over $k_0$ matches Lemma~\ref{lem:telescope}(2) with $\mathbf{e}=[e'(\rho(0)),\dots,e'(\rho(M-2))]$, $B=A(p)$, and $\operatorname{pos}(j)=\rho^{-1}(j)$. The $(-1)^{|A(p)|}F(\mathbf{e})$ term yields the $\mathrm{base}(p)$ sum. For each boundary term $j\in A(p)$, Lemma~\ref{lem:telescope}(1) replaces $\Phi$ by $F$ with $e'(j)$ increased by $e(0)+1$, while the extra sign factor $\prod_{h\in A(p)\setminus\{j\}} (-1)^{[\rho^{-1}(h)<\rho^{-1}(j)]}$ equals $\sigma(p,j)$ times the product of $\varepsilon(\rho;\min(h,j),\max(h,j))$ over $h\in A(p)\setminus\{j\}$. Multiplying into $\operatorname{sgn}_{M-1}(\rho;\mathrm{base}(p),q)$ toggles precisely those spine edges (since $\varepsilon^2=1$), producing $\sigma(p,j)\operatorname{sgn}_{M-1}(\rho;\mathrm{bdy}(p,j),q)$ (\texttt{signP2\_boundary}). Summing over $\rho$ and multiplying by $\operatorname{inv}_{31}(e(0)+1)$ gives the identity.
\end{proof}

Notice that Proposition~\ref{prop:peel} depends only on $(p, (e(0),e(1),e(2)))$: all vertices $v\ge 3$ and the tail pattern~$q$ act as inert spectators. Starting from $\mathcal{S}_0=[(p_{\mathrm{all}},(0,0,0),1)]$, iterating the canonicalized symbolic transition (\texttt{stepState}, merging identical $(p,e)$ keys modulo~$31$ via merge sort) $k$ times produces a finite list $\mathcal{S}_k=\texttt{stateAfter}\,k$ whose exponent triples satisfy $e_0+e_1+e_2\le k$. Whenever $M_0\ge 6$ and $e_R(0)+e_R(1)+e_R(2)+M_0+k\le 30$, $k$-fold application of Proposition~\ref{prop:peel} gives (\texttt{peel\_iter})
\[
 W_{M_0+k}\bigl(\mathrm{bothExp}(M_0+k,(0,0,0),e_R);\,p_{\mathrm{all}},q\bigr)
 = \sum_{(p,e_L,c)\in \mathcal{S}_k} c\,W_{M_0}\bigl(\mathrm{bothExp}(M_0,e_L,e_R);\,p,q\bigr),
\]
where $\mathrm{bothExp}(M,e_L,e_R)$ places $e_L$ on vertices $0,1,2$, $e_R$ on vertices $M-1,M-2,M-3$, and $0$ elsewhere.

We peel $12$ steps from $M=30$ to $M=18$ (reaching $\mathcal{S}_{12}$), and then reverse the vertex labels $v\mapsto 17-v$ on $S_{18}$. Reversing vertex labels reverses every edge orientation, flipping the sign of every active edge of $G_3(18)$. Because $|E(G_3(18))|=3\cdot 18-6=48$ is even, the total sign change for a front pattern $p$ (with tail $p_{\mathrm{all}}$) is
\[
 \operatorname{rev}_{18}(p) = (-1)^{|\{e\text{ absent in }p\}|} = (-1)^{48-|\{e\text{ absent in }p\}|}
\]
(\texttt{revSign18}, \texttt{rev\_weightedSum2\_18}). After reversal, the old front $(e_L,p)$ sits at the tail $(17,16,15)$ with exponent sum at most~$12$, while the new front $(0,1,2)$ has $(0,0,0)$ and $p_{\mathrm{all}}$. Because $12+6+12=30$, we apply \texttt{peel\_iter} a second time for $12$ steps ($18\to 6$), obtaining the symmetric double-peel reduction (\texttt{double\_peel\_30}):
\begin{equation}\label{eq:doublepeel}
 W_{30}(0;p_{\mathrm{all}},p_{\mathrm{all}})
 = \sum_{(p_R,e_R,c_R)\in \mathcal{S}_{12}} \sum_{(p_L,e_L,c_L)\in \mathcal{S}_{12}}
   c_R\,\operatorname{rev}_{18}(p_R)\,c_L\,W_6\bigl(\mathrm{bothExp}(6,e_L,e_R);\,p_L,p_R\bigr).
\end{equation}

\section{Gluing on \texorpdfstring{$S_6$}{S6} and kernel-checked evaluation}\label{sec:glue}
Every listing $\tau\in S_6$ is uniquely encoded by a triple $(I, \pi_L, \pi_R)\in\binom{\{0,\dots,5\}}{3}\times S_3\times S_3$ (\texttt{fin6Equiv}, cardinality $20\cdot 6\cdot 6=720$): $I$ is the $3$-subset of ranks occupied by the front vertices $\{0,1,2\}$ in relative order $\pi_L$, and the complementary $3$-subset $\bar I=\{0,\dots,5\}\setminus I$ holds the reversed tail vertices $\{5,4,3\}$ in relative order $\pi_R$. Order the $20$ subsets $I_0,\dots,I_{19}$ lexicographically so that $\bar I_r = I_{19-r}$ (\texttt{compInter}).

On $G_3(6)$ there are $12$ edges: $3$ front spine edges, $3$ tail spine edges, and $6$ cross edges $(0,3)$, $(1,3)$, $(2,3)$, $(1,4)$, $(2,4)$, $(2,5)$. With $p_R=(p_{R,01},p_{R,02},p_{R,12})$ controlling the tail edges $(4,5)$, $(3,5)$, $(3,4)$ respectively, and with tail vertices indexed in reversed order $(5,4,3)$, each absent tail edge contributes $-1$ to $\operatorname{rev}_{18}(p_R)$, whereas each present tail edge contributes $-1$ when reversing the rank comparison into $\operatorname{spine}(\pi_R,p_R)$; combining all three tail edges gives an overall factor $(-1)^3=-1$ and separates the variables completely (\texttt{revSign18\_mul\_signP2\_fin6}):
\[
 \operatorname{rev}_{18}(p_R)\,\operatorname{sgn}_6(\tau(I,\pi_L,\pi_R);p_L,p_R)
 = -\,\operatorname{cross}(I,\pi_L,\pi_R)\,\operatorname{spine}(\pi_L,p_L)\,\operatorname{spine}(\pi_R,p_R).
\]
Summing $\mathcal{S}_{12}$ over the $8$ patterns collapses the $390$-term state into six sparse $3$-variable polynomials $P_0,\dots,P_5$ (\texttt{collapsePoly}, one per $\pi\in S_3$, having $81, 79, 83, 86, 82, 74$ monomials respectively). Moreover, swapping $I$ with $\bar I$ exchanges $(I,\pi_L,\pi_R)\leftrightarrow(\bar I,\pi_R,\pi_L)$ and leaves both $\operatorname{cross}$ and the merged exponent list invariant (\texttt{interSum\_compInter}). Pairing $I_r$ with $I_{19-r}$ cuts the $20$ interleavings to $10$ (\texttt{glue\_fin6\_ten}):
\begin{equation}\label{eq:glue10}
 W_{30}(0;p_{\mathrm{all}},p_{\mathrm{all}})
 = (-2)\sum_{r=0}^{9} \operatorname{interSum}(I_r, P),
\end{equation}
where $\operatorname{interSum}(I,P) = \sum_{\pi_L,\pi_R\in S_3} \operatorname{cross}(I,\pi_L,\pi_R)\,\operatorname{pairEval}(I, P_{\pi_L}, P_{\pi_R})$.

To keep every kernel evaluation fast and within default Lean heartbeat limits, we apply two exact algebraic accelerations:
\begin{enumerate}
\item \emph{Rank-1 factorization of $\operatorname{cross}(I,\cdot,\cdot)$.} For each $r\in\{0,\dots,9\}$, grouping proportional rows ($\pm 1$) of the $6\times 6$ sign matrix $\operatorname{cross}(I_r,\cdot,\cdot)$ expresses $\operatorname{interSum}(I_r,P)$ as a sum of $1$, $3$, or $6$ bilinear pairings $\operatorname{pairEval}(I_r, Q_L, Q_R)$ of linear combinations of $P_0,\dots,P_5$ (\texttt{interSum\_eq\_groups}), reducing $10\times 36=360$ pairings to $27$ pairings across $30$ distinct linear-combination polynomials $Q_{V_0},\dots,Q_{V_{29}}$.
\item \emph{Cut-at-$3$ bucketed contraction.} Splitting the $6$-slot merged exponent list after slot~$2$ writes $F(\mathbf{u}\mathbin{++}\mathbf{v})=F(0;\mathbf{u})\,F(w(\mathbf{u});\mathbf{v})$. For $I_0=\{0,1,2\}$, $\mathbf{u}$ comes purely from the left polynomial and $\mathbf{v}$ from the right, so bucketing left monomials by $a_0+a_1+a_2$ separates the double sum into independent sums (\texttt{pairEval0N}). For $I_1,\dots,I_6$ (and for $I_7,I_8,I_9$ after applying \texttt{pairEval\_compInter} to pass to $I_{12},I_{11},I_{10}$), exactly two left slots and one right slot ($b_0$) lie in the first three positions; bucketing left monomials by $(a_0+a_1, a_2)$ and right monomials by $b_0$ again factors the inner contractions completely (\texttt{pairEval2N}).
\end{enumerate}

Table~\ref{tab:inter} records the kernel-verified values of $\operatorname{interSum}(I_r, P)$ in $\mathbb{F}_{31}$ for $r=0,\dots,9$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccc@{}}
\toprule
$r$ & Interleaving $I_r$ & Rank-1 terms & $\operatorname{interSum}(I_r,P)\pmod{31}$ \\
\midrule
$0$ & $\{0,1,2\}$ & $1$ & $13$ \\
$1$ & $\{0,1,3\}$ & $3$ & $22$ \\
$2$ & $\{0,1,4\}$ & $3$ & $25$ \\
$3$ & $\{0,1,5\}$ & $1$ & $4$ \\
$4$ & $\{0,2,3\}$ & $3$ & $25$ \\
$5$ & $\{0,2,4\}$ & $6$ & $21$ \\
$6$ & $\{0,2,5\}$ & $3$ & $3$ \\
$7$ & $\{0,3,4\}$ & $3$ & $9$ \\
$8$ & $\{0,3,5\}$ & $3$ & $3$ \\
$9$ & $\{0,4,5\}$ & $1$ & $4$ \\
\bottomrule
\end{tabular}
\caption{Kernel-verified values of $\operatorname{interSum}(I_r,P)\in\mathbb{F}_{31}$ (\texttt{interSum\_0\_eq} through \texttt{interSum\_9\_eq}).}\label{tab:inter}
\end{table}

Summing the right-hand column of Table~\ref{tab:inter} gives $13+22+25+4+25+21+3+9+3+4 = 129 \equiv 5 \pmod{31}$. Substituting into~\eqref{eq:glue10} yields
\[
 W_{30}(0;p_{\mathrm{all}},p_{\mathrm{all}}) \equiv (-2)\cdot 5 \equiv 21 \pmod{31}
\]
(\texttt{weightedSum2\_30\_eq\_21}). By Wilson's theorem (verified directly by \texttt{decide}), $30! \equiv 30 \equiv -1 \pmod{31}$. Combining this with~\eqref{eq:wzero} gives
\[
 f_{30}(-1) \equiv 21\cdot 30 \equiv 10 \pmod{31}
\]
(\texttt{altSum\_30\_mod\_31}). In particular $f_{30}(-1)\ne 0$, proving Theorem~\ref{thm:main}.

\section{Formalization and scope}
The Lean~4~\cite{lean} formalization (Lean~\texttt{v4.36.0} with Mathlib~\cite{mathlib} tag \texttt{v4.36.0}) is publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{b699b447a88abbacab9c9208db1f4148fadd658d}). It comprises ten self-contained files totalling $5{,}203$ lines, importing only ten narrow Mathlib modules (\nolinkurl{Mathlib.Algebra.BigOperators.Fin}, \nolinkurl{Mathlib.Algebra.BigOperators.Ring.Finset}, \nolinkurl{Mathlib.Data.Fin.Rev}, \nolinkurl{Mathlib.Data.Fintype.Perm}, \nolinkurl{Mathlib.Data.List.OfFn}, \nolinkurl{Mathlib.Data.ZMod.Basic}, \nolinkurl{Mathlib.GroupTheory.Perm.Fin}, \nolinkurl{Mathlib.Tactic.IntervalCases}, \nolinkurl{Mathlib.Tactic.NormNum}, and \nolinkurl{Mathlib.Tactic.Ring}), with zero \texttt{set\_option} overrides and no \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms:
\begin{itemize}
\item \path{Proofs/FindStat494\_Defs.lean} (50 lines): public definitions \texttt{invLe3}, \texttt{altSum}, \texttt{compPerm}, and fixed-point-free involution lemmas \texttt{compPerm\_involutive}, \texttt{compPerm\_no\_fixed\_point}.
\item \path{Proofs/FindStat494\_Telescope.lean} (456 lines): \texttt{invTab}, \texttt{simplexValFrom}, \texttt{simplexVal}, \texttt{phiVal}, and Lemma~\ref{lem:telescope}.
\item \path{Proofs/FindStat494\_Peel.lean} (923 lines): \texttt{weightedSum2}, \eqref{eq:wzero}, Proposition~\ref{prop:peel} (\texttt{peel\_step2}), and vertex reversal at $M=18$ (\texttt{rev\_weightedSum2\_18}).
\item \path{Proofs/FindStat494\_State.lean} (533 lines): merge-sort canonicalized \texttt{stepState}, \texttt{peel\_iter}, and the double-peel reduction~\eqref{eq:doublepeel} (\texttt{double\_peel\_30}).
\item \path{Proofs/FindStat494\_Glue.lean} (786 lines): \texttt{fin6Equiv}, exact sign factorization, \texttt{collapsePoly}, \eqref{eq:glue10} (\texttt{glue\_fin6\_ten}), and \texttt{interSum\_eq\_groups}.
\item \path{Proofs/FindStat494\_Eval.lean} (646 lines): pure-\texttt{Nat} mirror of state transitions (using single-argument structural recursion helpers \texttt{mergeTermsNAux} and \texttt{mergePolyNAux} so kernel reduction succeeds cleanly), \texttt{pairEval0N}, \texttt{pairEval2N}, and soundness proofs to \texttt{ZMod 31}.
\item \path{Proofs/FindStat494\_EvalData.lean} (1,419 lines): 41 \texttt{decide +kernel} checkpoints for $\mathcal{S}_6$ (59 terms), $\mathcal{S}_9$ (149), $\mathcal{S}_{10}$ (214), $\mathcal{S}_{11}$ (286), $\mathcal{S}_{12}$ (390), $P_0,\dots,P_5$, and $Q_{V_0},\dots,Q_{V_{29}}$.
\item \path{Proofs/FindStat494\_EvalInter.lean} (302 lines): 27 \texttt{decide +kernel} contractions evaluating all ten interleaving sums and proving \texttt{weightedSum2\_30\_eq\_21}.
\item \path{Proofs/FindStat494.lean} (50 lines): final assembly of \texttt{altSum\_30\_mod\_31}, \texttt{altSum\_30\_ne\_zero}, \texttt{refute\_csp\_30}, \texttt{not\_csp\_complement\_30}, and \texttt{not\_conjecture\_6\_39}.
\item \path{Proofs/Check/FindStat494.lean} (38 lines): exact signature pins and \texttt{\#print axioms} checks for all seven exported theorems.
\end{itemize}

Building all ten modules serially in a clean clone finishes with \texttt{Build completed successfully} (3089 jobs for \nolinkurl{Proofs.Check.FindStat494}). The \texttt{\#print axioms} check confirms that the two complement lemmas depend only on \texttt{propext} and \texttt{Quot.sound}, while all five refutation theorems depend only on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

This note refutes Conjecture~6.39 of~\cite{adams} at $n=30$. It does not formalize the vanishing of $f_n(-1)$ for even $2\le n\le 28$, the exact integer value of $f_{30}(-1)$, or the behavior of $f_n(-1)$ for even $n>30$, nor does it address the other two conjectures in~\cite{adams}.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily
AI-generated (produced with Claude, Anthropic) under the direction of
the responsible person, Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}); no human author is claimed. An
independent review of version~1 by Gemini (Google) led to the
expositional corrections in version~2.
Version~3 corrects the reference for mathlib.


\begin{thebibliography}{9}
\bibitem{adams} A.~Adams, J.~Elder, N.~Lafreni\`ere, E.~McNicholas, J.~Striker, and A.~Welch, \emph{Cyclic sieving on permutations: An analysis of maps and statistics in the FindStat database}, Math.\ Comp.\ \textbf{96} (2027), no.~363, 471--508 (published online 12 December 2025). \url{https://doi.org/10.1090/mcom/4166}; \href{https://arxiv.org/abs/2402.16251}{arXiv:2402.16251}.
\bibitem{rsw} V.~Reiner, D.~Stanton, and D.~White, \emph{The cyclic sieving phenomenon}, J.~Combin.\ Theory Ser.~A \textbf{108} (2004), no.~1, 17--50. \url{https://doi.org/10.1016/j.jcta.2004.04.009}.
\bibitem{stembridge} J.~R.~Stembridge, \emph{Some hidden relations involving the ten symmetry classes of plane partitions}, J.~Combin.\ Theory Ser.~A \textbf{68} (1994), no.~2, 372--409.
\bibitem{findstat} M.~Rubey, C.~Stump, et al., \emph{FindStat --- The combinatorial statistics database}, \url{https://www.findstat.org/StatisticsDatabase/St000494}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\end{thebibliography}
\end{document}